\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\RequirePackage[unicode,bookmarksnumbered,pdfdisplaydoctitle,
  colorlinks,allcolors=kiwilink]{hyperref}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\provenance}{\declaration{Provenance and use of AI}}
\newcommand{\funding}{\Needspace{3\baselineskip}\declaration{Funding and competing interests}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\kiwirunningheads

\kiwititle{Wet-part variance bounds}{Wet-part bounds for the variance of random polytopes}
\kiwiauthor
\date{January 2, 2027}

\begin{document}
\begin{abstract}
We prove the variance upper bounds conjectured by Bárány and Reitzner for every convex body of volume one in fixed dimension. These match their lower bounds and settle the conjecture. If the part covered by caps of volume at most $1/n$ has volume $w$, then the variance of hull volume has order $w/n$ and that of each face count has order $nw$. The bounds are uniform over the body for both fixed-size and Poisson samples. A weighted Laplace transform bounds the operator that pairs two points lying in a common small cap.
\end{abstract}
\maketitle

\section{Introduction}

Adding a point to a random polytope changes no face if the point
falls inside the hull. When it falls outside, it may see many facets.
The second event is rare, but rarity alone does not bound the variance.
We control the number of facets visible from the new point by
estimating an integral operator on the underlying body.

Let $d\ge2$ be fixed and $K\subset\mathbb R^d$ a convex body (a compact convex set with nonempty interior) of volume one. A cap is the intersection of $K$ with a closed halfspace. Write
\[
 v(x)=\min_{C\ni x}|C|,\qquad W(t)=\{x\in K:v(x)\le t\},\qquad w(t)=|W(t)|,
\]
where $x\in K$, the minimum is over caps and $|\cdot|$ denotes volume. Let $K_n$ be the convex hull of $n$ independent uniform points of $K$, and $\Pi_n$ the analogous hull of a Poisson sample of mean $n$. Write $f_i$ for the number of $i$-faces. A hull of dimension $k<d$ has zero ambient volume and counts as its own unique $k$-face. The empty hull has zero volume and no faces.

We write $a\lesssim_d b$ if $a\le C_d b$ for some constant depending only on $d$, and $a\asymp_d b$ if both $a\lesssim_d b$ and $b\lesssim_d a$.

\begin{theorem}\label{thm:main}
Let $P=K_n$ for integer $n$ or $P=\Pi_n$ for real $n$. For all sufficiently large $n$,
\begin{equation}\label{eq:variance}
 \boxed{\qquad
 \operatorname{Var}|P|\asymp_d n^{-1}w(1/n),\qquad
 \operatorname{Var}f_i(P)\asymp_d n\,w(1/n)\quad(0\le i\le d-1).
 \qquad}
\end{equation}
The comparison constants and the threshold for $n$ depend only on $d$.
\end{theorem}

The lower bounds are due to Bárány and Reitzner~\cite[Theorems~1.3 and~2.1]{BR}.
We prove the matching upper bounds. The outstanding case was that of
general convex bodies in dimension $d\ge3$.

\subsection{The variance conjecture}

The probability that a new point falls outside $K_n$ is the expected
missing volume $\mathbb E|K\setminus K_n|$. Bárány and Larman~\cite{BL}
showed that it is comparable to $w(1/n)$ with constants depending
only on $d$. For every $i$, the expected number of $i$-faces has
order $n\,w(1/n)$ by Bárány~\cite{B89} (see also~\cite[Theorem~6.2]{B}).
Pafis~\cite[Theorem~1.3]{Pafis} extends the latter estimate to
log-concave sampling with the corresponding wet part.

Bárány and Reitzner~\cite[p.~1988]{BR} conjectured both orders
in~\eqref{eq:variance} for the fixed-size model. For polytopes they
proved upper bounds depending on the number of flags~\cite[Theorem~1.1 and p.~1989]{BR}
and central limit theorems in the Poisson model~\cite[Theorem~1.1]{Poisson}.
For simple polytopes Calka and Yukich~\cite{Simple} give variance
asymptotics in the Poisson model. For smooth bodies see
Reitzner~\cite{Jackknife,CLT} and Calka and Yukich~\cite{ref2}.
In the plane, Bárány and Steiger~\cite[Theorem~1.2]{BS} obtained the
fixed-size bounds and Pardon obtained bounds in both models
\cite[Theorem~1.2 and Corollary~1.4]{ref1}, \cite{Uniform}.
Thäle~\cite{Thale} gives uniform normal approximation bounds in the plane.
For three-dimensional cylinders with smooth, positively curved bases,
Fang~\cite{FangCircular,FangSmooth} gives leading constants for face-count
variances and proves central limit theorems. The circular cylinder
is a special case of the problem on facet fluctuations posed by
Besau, Gusakova and Thäle~\cite[Open Problem~5.6]{BGT}.

Both estimates in~\eqref{eq:variance} appear in my manuscript~\cite{First},
recorded by GitHub on 14 December 2026 at 07:22 UTC and archived
unchanged on 30 December~\cite{Archive}. Rangineeni's preprint,
first posted on 28 December, gives the same volume variance estimate
for integer $n$ and a Wasserstein rate of normal approximation in
both models~\cite[version~2, Theorem~2]{R}. The proof bounds the
multiplicity of enlarged caps by induction on dimension.
The preprint also reports a Lean proof of the uniform fixed-size
volume central limit theorem~\cite[version~2, Theorem~1]{R},
answering Vu's volume conjecture~\cite[Conjecture~1.1]{VuCLT}.

The companion manuscript~\cite[Theorem~1.1]{Joint} builds on the
argument given here. It extends both estimates in~\eqref{eq:variance}
to full-dimensional log-concave sampling, with sampling probability
in place of volume, and proves a joint limit theorem.

\subsection{Proof strategy}
Following Reitzner~\cite{Jackknife} and Bárány and Reitzner~\cite{BR}, we use Efron--Stein to reduce the variance to the mean squared change upon adding a point $x$. To bound this change we count the facets visible from $x$, grouping them by the volumes of the caps they cut off. Bárány and Reitzner~\cite[pp.~1998--1999]{BR} proposed a geometric conjecture that would imply the required bounds. For covering caps $C_j$ at scale $t$ and $D_i$ at scale $T$, the difficult direction is to control the multiplicity of the intersections by showing
\[
 \sum_{i,j}|D_i\cap C_j|\lesssim_d \sum_i |D_i\cap W(t)|.
\]
In the formulation of Bárány and Steiger~\cite[Conjecture 2.3]{BS}, $0<t\le qT$ for a fixed $q\in(0,1)$ and sufficiently small $T$. Their Theorem~1.4 implies this estimate in the plane.

We bypass this conjecture by estimating pairs of visible facets directly. Each visible facet has $d$ vertices in a cap with $x$. Replacing tuples of vertices by their barycenters reduces the pair count at scale $t$ to a second moment of
\[
 V_t(x)=|\{y\in K:x,y\text{ belong to a common cap of volume at most }t\}|.
\]
Vu's concentration bound~\cite{Vu}, in the form given in the linked
preprint of Bárány~\cite[Corollary~12.2]{B}, controls the volume variance using
$\sup_x V_t(x)$ at a scale of order $(\log n)/n$.
Instead we estimate the second moment at each scale.
Our key bound is $\int_K V_t^2\lesssim_d t^2w(t)$.
The indicator of the common-cap relation is bounded by $2d!\,t$
times the kernel of $L^*L$, where $L$ is a weighted Laplace
transform with norm at most $(2\pi)^{d/2}$. Applying this operator
bound to the wet-part indicator gives the second moment.
The probability that the remaining sample misses the cap supplies
exponential decay for $nt$ large.

\section{A weighted Laplace transform}

We seek a positive kernel that becomes large when the midpoint of two points approaches a supporting plane. The support function gives a weight measuring the distance to that plane in each direction.
Write $h(\xi)=\sup_{x\in K}\langle x,\xi\rangle$ and define
\[
 Lf(\xi)=\int_K e^{\langle x,\xi\rangle-h(\xi)} f(x)\,dx.
\]
\begin{proposition}\label{prop:laplace}
For every $f\in L^2(K)$,
\begin{equation}\label{eq:laplace}
 \|Lf\|_{L^2(\mathbb R^d)}\le(2\pi)^{d/2}\|f\|_{L^2(K)}.
\end{equation}
\end{proposition}

\begin{proof} Take compactly supported $g\in L^2(\mathbb R^d)$. For complex $\zeta$ set
\[
 F(\zeta)=\int_{\mathbb R^d}\int_K
 e^{\zeta(\langle x,\xi\rangle-h(\xi))}
 f(x)\overline{g(\xi)}\,dx\,d\xi .
\]
On $K\times\operatorname{supp}g$ the coefficient $\langle x,\xi\rangle-h(\xi)$ is bounded, so $F$ is entire. The coefficient is nonpositive by the definition of $h$. Thus $|F(\zeta)|\le\|f\|_1\|g\|_1$ on the closed right half-plane. For $u\in\mathbb R\setminus\{0\}$, the factor $e^{-iu h(\xi)}$ has modulus one. Extending $f$ by zero and applying Cauchy--Schwarz and Plancherel with frequency $u\xi$ gives
\[
 |F(iu)|\le (2\pi)^{d/2}|u|^{-d/2}\|f\|_2\|g\|_2.
\]
For $\epsilon>0$ apply the maximum modulus principle on growing right half-disks to
\[
 \frac{\zeta^{d/2}}{(1+\epsilon\zeta)^d}F(\zeta).
\]
Here $\zeta^{d/2}$ is the principal branch, extended by zero at the origin. On the imaginary axis the modulus is bounded by $(2\pi)^{d/2}\|f\|_2\|g\|_2$. On the semicircles it tends uniformly to zero as the radius grows, since $|1+\epsilon\zeta|\ge\epsilon|\zeta|$ there. Evaluating at $1$ and letting $\epsilon\downarrow0$ gives
\[
 |\langle Lf,g\rangle|=|F(1)|\le(2\pi)^{d/2}\|f\|_2\|g\|_2.
\]
Since $Lf$ is locally bounded and the test functions are dense in $L^2$, duality gives \eqref{eq:laplace}.
\end{proof}

\section{The common-cap operator}

We show that the indicator that $x,y$ share a cap of volume at most $t$ is bounded by a constant times $tA(x,y)$, where $A$ is the kernel of $L^*L$. This requires a lower bound for $A$.

Define the nonnegative symmetric kernel
\[
 A(x,y)=\int_{\mathbb R^d}e^{\langle x+y,\xi\rangle-2h(\xi)}\,d\xi .
\]
For nonnegative $f,g\in L^2(K)$, Tonelli's theorem and Proposition~\ref{prop:laplace} yield
\begin{equation}\label{eq:bilinear}
 \int_K\int_K A(x,y)f(x)g(y)\,dx\,dy
 =\int_{\mathbb R^d}Lf(\xi)Lg(\xi)\,d\xi
 \le (2\pi)^d\|f\|_2\|g\|_2 .
\end{equation}
If the midpoint $z=(x+y)/2$ is interior to $K$, then $h(\xi)-\langle z,\xi\rangle\ge\delta|\xi|$ for some $\delta>0$. Thus $A$ is finite for almost every pair and may be infinite at exceptional pairs.

Write $M_z=K\cap(2z-K)$ for the Macbeath region centered at $z$.
\begin{lemma}\label{lem:polar}
For $z=(x+y)/2\in\operatorname{int}K$ and $D=K-z$,
\begin{equation}\label{eq:polar}
 A(x,y)=\frac{d!}{2^d}|D^\circ|
 \ \ge\ \frac{1}{d!\,|M_z|},
\end{equation}
where $D^\circ=\{\xi:h_D(\xi)\le1\}$ is the polar.
\end{lemma}
\begin{proof}
The integrand is $e^{-2 h_D(\xi)}$. The sublevel set $\{h_D\le s\}$ has volume $s^d|D^\circ|$ for $s\ge0$, so integration in $s$ gives the equality.

For the inequality choose $v_1,\ldots,v_d$ in $D^\circ$ maximizing the absolute determinant $a>0$, and denote their dual basis by $v_1^*,\ldots,v_d^*$. Every vector of $D^\circ$ has all its coefficients in this basis of $v_i$ bounded in absolute value by one, by replacing one column of the determinant. Hence each $\pm v_i^*$ belongs to $D$ by bipolarity, and their convex hull lies in $D\cap(-D)=M_z-z$. Also $D^\circ$ contains the simplex spanned by $0,v_1,\ldots,v_d$. Thus
\[
 |M_z|\ge \frac{2^d}{d!a},\qquad |D^\circ|\ge\frac{a}{d!},
\]
which gives \eqref{eq:polar}.
\end{proof}

For $t>0$, write $R_t(x,y)=1$ if $x,y$ lie in a common cap of volume at most $t$, and $0$ otherwise. This is a measurable relation. One can minimize the volume of a cap containing the points over the compact sphere of directions, using in each direction the smallest halfspace with that normal containing both points. The cap volumes depend continuously on direction and offset. The same observation applies to any fixed finite tuple.

\begin{proposition}[Common-cap estimate]\label{prop:cap}
For $t>0$ the integral operator with kernel $R_t$ has norm at most $2d!(2\pi)^d t$ on $L^2(K)$. In particular $V_t(x)=\int_K R_t(x,y)\,dy$ satisfies
\begin{equation}\label{eq:cap}
 \boxed{\qquad \int_K V_t^2\lesssim_d t^2 w(t),\qquad
 \int_K V_t\lesssim_d t\,w(t).\qquad}
\end{equation}
\end{proposition}
\begin{proof}
If $R_t(x,y)=1$, the midpoint $z$ lies in the same cap. A halfspace containing the center $z$ of $M_z$ contains at least half the volume of this centrally symmetric set. Thus $|M_z|\le2t$. Lemma~\ref{lem:polar} gives
\[
 R_t(x,y)\le 2d!\,t\,A(x,y)
 \quad\text{for almost every }(x,y)\in K^2.
\]
Testing \eqref{eq:bilinear} against absolute values proves the operator bound. The relation is supported on $W(t)\times W(t)$, so $V_t=R_t\mathbf1_{W(t)}$. Applying the norm bound and squaring gives the first estimate in \eqref{eq:cap}. The second follows by Cauchy--Schwarz on $W(t)$.
\end{proof}

The classical wet-part comparison of Bárány and Larman~\cite[Theorem~7]{BL}
has exponent $d$ at small scales (see also the linked preprint of
Bárány~\cite[Corollary~7.3]{B}).
Giannopoulos and Pafis~\cite[Theorem~1.1]{GP} prove a nearly linear
bound for log-concave probability measures when $0<s<1/\lambda$.
Here we need only the quadratic bound
\begin{equation}\label{eq:scale}
 w(\lambda s)\lesssim_d \lambda^2 w(s)\qquad (\lambda\ge1,\ s>0).
\end{equation}
To derive it from Proposition~\ref{prop:cap}, put $t=\lambda s$.
For $s\ge1$ both wet parts equal $K$.
Otherwise each $x\in W(t)$ belongs to a cap of volume between
$s$ and $t$, since we may enlarge a smaller cap by translating its
bounding hyperplane. This cap contains a subcap of volume $s$,
all of whose points lie in $W(s)$ and share the larger cap with $x$.
Thus Proposition~\ref{prop:cap} gives
\[
 s\,w(t)\le \langle R_t\mathbf1_{W(s)},\mathbf1_{W(t)}\rangle
 \lesssim_d t\sqrt{w(s)w(t)}.
\]
Squaring and cancelling $w(t)>0$ gives~\eqref{eq:scale}.

\section{Counting tuples through their barycenters}

A visible facet has $d$ defining points. To apply Proposition~\ref{prop:cap} to a pair of facets we reduce each tuple of points to one barycenter.
\begin{lemma}\label{lem:tuple}
For $x\in K$, $t>0$ and $1\le q\le d$, the measure of ordered $q$-tuples in $K^q$ lying in a common cap of volume at most $t$ with $x$ is at most
\begin{equation}\label{eq:tuple}
 C_d\, t^{q-1} V_t(x).
\end{equation}
\end{lemma}
\begin{proof}
For $q=1$ the measure is $V_t(x)$. For $q>1$ replace the last point by the barycenter $z$ of the tuple. The inverse change of variables has Jacobian $q^d$. Convexity gives $R_t(x,z)=1$.

For each point $b$ of the tuple, $z-(b-z)/(q-1)$ is the mean of the other points and $z+(b-z)/(q-1)$ belongs to $[z,b]$. Both belong to $K$, so $b\in z+(q-1)(M_z-z)$. At fixed $z$ each of the $q-1$ free points therefore ranges over a set of volume at most $(q-1)^d |M_z|\le2(q-1)^d t$. The remaining $z$-integral is at most $V_t(x)$. Multiplication by the Jacobian gives \eqref{eq:tuple}.
\end{proof}

\section{The second moment of the visible facets}

Add an independent uniform point $x$ to $K_n$. Almost surely the points are in general position. A visible facet $F$ of $K_n$ is one with $x$ strictly on the exterior side of its supporting plane. Write $C_F$ for the corresponding closed exterior cap of $K$. Set $t_j=2^j/n$ for $j\ge0$. Let $H_j$ count visible facets with $|C_F|\in(t_j/2,t_j]$, except that $H_0$ counts all with $|C_F|\le1/n$.
\begin{lemma}\label{lem:visible}
For $n\ge4d$ and $j\ge0$,
\begin{equation}\label{eq:visible}
 \mathbb E H_j^2\lesssim_d (1+nt_j)^{2d} e^{-n t_j/4} w(t_j).
\end{equation}
\end{lemma}

\begin{proof}
Put $t=t_j$. Expand the square into ordered pairs of defining $d$-subsets of the sample with overlap $l$, $0\le l\le d$. There are at most $C_d n^{2d-l}$ such pairs at each $l$. Fix $x$ and condition on the $2d-l$ defining points. The sides of their hyperplanes containing $x$ are determined almost surely. If the pair contributes, the remaining sample must avoid the open exterior caps, and for $j\ge1$ at least one such cap has volume greater than $t/2$. For a nonempty band $j\ge1$ we have $t<2$. The conditional probability of avoiding the caps is at most
\[
 (1-t/2)^{n-2d+l}\le e^{-nt/4},
\]
since $n-2d+l\ge n/2$. For $j=0$ the bound one costs a factor of $e^{1/4}$, as $nt=1$.

For $l<d$ apply Lemma~\ref{lem:tuple} to the first $d$ points and separately to the $d-l$ fresh points in the second subset, ignoring the shared points in this second test. The fresh points still have to lie with $x$ in a common cap of volume at most $t$. For fixed $x$ these two tests are on disjoint sets of independent variables. Thus the measure of allowable defining points is at most
\[
 C_d\,t^{2d-l-2}V_t(x)^2 .
\]
By Proposition~\ref{prop:cap} its integral over $x$ is at most $C_d t^{2d-l}w(t)$. For $l=d$ a single $d$-tuple suffices, and \eqref{eq:tuple} with the first-moment estimate in \eqref{eq:cap} gives $C_d t^d w(t)$. Thus for every $l$ the contribution to $\mathbb E H_j^2$ is at most
\[
 C_d n^{2d-l}e^{-nt/4} t^{2d-l} w(t).
\]
Summing over $0\le l\le d$ proves \eqref{eq:visible}.
\end{proof}

\section{From visible facets to variance}

\begin{lemma}\label{lem:change}
For a full-dimensional hull in general position with the new point $x$,
\[
 0\le |K_{n+1}|-|K_n|\le \sum_j t_j H_j,\qquad
 |f_i(K_{n+1})-f_i(K_n)|\le C_d\sum_j H_j
\]
for each $0\le i<d$.
\end{lemma}
\begin{proof}
There is no change if $x$ is inside the hull. Otherwise, each segment from $x$ to the hull first meets its boundary in a visible facet. Hence the added region is covered by pyramids from $x$ over visible facets, each contained in the corresponding exterior cap. This proves the volume estimate.

Each nonvisible old facet persists, by general position. Hence a lost face lies in a visible facet, with at most $2^d$ possibilities per facet by simpliciality.

A new face must contain $x$. A supporting hyperplane exposing a face disjoint from $x$ would expose the same face of the old polytope. Each new facet is the join of $x$ with an old ridge, since its other $d-1$ vertices span the intersection of the supporting hyperplane with the old polytope. Such a ridge borders a visible facet. The outward normal of the new supporting hyperplane exposes exactly the ridge on the old polytope. It lies in the relative interior of the normal cone there, so it is a strictly positive combination of the two old outward facet normals. Evaluating the corresponding supporting inequalities at $x$ gives equality for this combination, with neither individual inequality tight, so one is violated. There are at most $d$ such ridges per visible facet, each giving at most one new facet, and at most $2^d$ faces per new facet. Every new face belongs to one of these facets, so these two estimates bound the absolute change in every face count.
\end{proof}

\begin{corollary}\label{cor:add}
For $n\ge n_0(d)$ and $0\le i<d$,
\begin{equation}\label{eq:increment}
 \begin{aligned}
 \mathbb E\big(|K_{n+1}|-|K_n|\big)^2 &\lesssim_d n^{-2} w(1/n),\\
 \mathbb E\big(f_i(K_{n+1})-f_i(K_n)\big)^2 &\lesssim_d w(1/n).
 \end{aligned}
\end{equation}
\end{corollary}
\begin{proof}
We apply the $L^2$ triangle inequality in Lemma~\ref{lem:change}, then Lemma~\ref{lem:visible} and \eqref{eq:scale} with $s=1/n$ and $\lambda=2^j$. We take $n\ge4d$.
Since $nt_j=2^j$, these estimates give
\[
 \|H_j\|_2\lesssim_d (1+2^j)^d e^{-2^j/8}2^j\sqrt{w(1/n)}.
\]
The right side is summable in $j$, even after multiplication by $2^j$. Thus the $L^2$ norm of the change in each face number is $O_d(\sqrt{w(1/n)})$. The weight $t_j=2^j/n$ saves a factor $1/n$ for the volume change. Squaring proves \eqref{eq:increment}.
\end{proof}

\Needspace{10\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\Phi$ denote volume or a face count and set $\delta=1$ for volume and $\delta=0$ for faces. In the fixed-size model, the Efron--Stein inequality~\cite{ES} bounds the variance by the sum of conditional variances averaged over the other points. The hull with one point deleted depends only on the remaining points, so its functional can replace the conditional mean at the cost of increasing the mean squared error. By symmetry,
\[
 \operatorname{Var}\Phi(K_n)
 \le n\,\mathbb E\big(\Phi(K_n)-\Phi(K_{n-1})\big)^2
\]
for the nested sample. Corollary~\ref{cor:add} and \eqref{eq:scale} give the upper bound $C_d n^{1-2\delta} w(1/n)$.

For any real mean $n$, let $k=\lfloor n\rfloor$ and let $N$ be Poisson with mean $n$, independent of the uniform sequence generating all $K_m$. Then $K_N$ has the law of $\Pi_n$. For $\lfloor n/2\rfloor\le m\le 2n$, telescoping the increments in $L^2$ gives
\[
 \mathbb E\big(\Phi(K_m)-\Phi(K_k)\big)^2
 \lesssim_d (m-k)^2 n^{-2\delta} w(1/n).
\]
Here \eqref{eq:scale} and monotonicity compare the wet parts in Corollary~\ref{cor:add}. Averaging over this range of $N$ costs at most $\mathbb E(N-k)^2=n+(n-k)^2\le n+1$ in place of $(m-k)^2$.

Outside the range, general position gives $|\Phi(K_m)|\le C_d(1+m)^d$. Writing $A=\{N<\lfloor n/2\rfloor\}\cup\{N>2n\}$, the Poisson tail inequality gives $\mathbb P(A)\le2e^{-cn}$ for an absolute $c>0$. By Cauchy--Schwarz,
\[
 \mathbb E\big[(\Phi(K_N)-\Phi(K_k))^2\mathbf1_A\big]
 \lesssim_d \big(\mathbb E(1+n+N)^{4d}\big)^{1/2}\mathbb P(A)^{1/2}
 \lesssim_d n^{2d}e^{-cn/2}.
\]
This is absorbed by the target bound since a continuous sweep produces a cap of volume $1/n$, giving $w(1/n)\ge1/n$. Consequently
\[
 \begin{aligned}
 \operatorname{Var}\Phi(K_N)
 &\le 2\operatorname{Var}\Phi(K_k)+2\mathbb E\big(\Phi(K_N)-\Phi(K_k)\big)^2\\
 &\lesssim_d n^{1-2\delta}w(1/n).
 \end{aligned}
\]
The lower bounds in \eqref{eq:variance} are Theorems 1.3 and 2.1 of Bárány and Reitzner~\cite{BR}. Their Poisson argument applies to real intensities, and they give a sketch for face counts. Their constants and thresholds depend only on $d$ by the convention on p.~1987. The accompanying Lean proof derives the lower bounds independently, including for nonintegral Poisson means.
\end{proof}

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
Theorem~\ref{thm:main} is formalized in Lean 4.35.0 with Mathlib v4.35.0 (commit \texttt{56a00585}). The theorem \texttt{wet\_part\_variance} in the namespace \texttt{KiwiLean.R191} gives both bounds for volume and each face count, uniformly over the body and in both models, including nonintegral Poisson means. The Lean proof derives the lower bounds internally, obtains the wet-part scale comparison from the common-cap operator and uses a Poisson Poincaré inequality. It uses only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The Lean sources are in \path{anc/formalization/}. For replay instructions run \texttt{python3 anc/replay.py -h}.

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2 and Claude Opus 5.6
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the theorem in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par

\Needspace{24\baselineskip}

\end{document}